\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\newcommand{\G}{\mathcal G}
\newcommand{\E}{\mathcal E}
\newcommand{\J}{\mathcal J}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\one}{\mathbf 1}
\newcommand{\av}[1]{\langle #1\rangle_h}
\newcommand{\ip}[2]{(#1,#2)_h}
\newcommand{\ns}[1]{\lVert #1\rVert_*}
\newcommand{\half}{\tfrac12}
\title{A rank transition in the sharp one-sweep bound for cyclic projections}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For $1/n<\alpha<1$, let $F_n(\alpha)$ be the largest product of
absolute values of adjacent entries of a correlation matrix with
eigenvalues at most $n\alpha$. This gives the sharp one-sweep norm
bound for cyclic projections under a Friedrichs number constraint.
Every maximizer
has rank $\lceil1/\alpha\rceil$. For all sufficiently large $n$ the
rank change at $\alpha=1/2$ produces a jump in the derivative of
$-n\log F_n$. The jump tends to $-2\mu\approx22.899948$, where $\mu$ is the third
largest eigenvalue of a Neumann problem. We obtain a uniform expansion
through order $n^{-2}$ with error $O(n^{-4})$ for bounded
$n^2(\alpha-1/2)$. The third eigenvector of a tridiagonal matrix
determines a feasible perturbation attaining the left slope.
\end{abstract}

\noindent\textbf{Key words.} cyclic projections, Friedrichs number,
correlation matrices, tridiagonal matrices, eigenvalue asymptotics

\smallskip
\noindent\textbf{MSC 2020.} 15A18, 15A60, 47A30

\section{Introduction}

Feshchenko \cite[Theorem~2.1 and Lemma~2.1]{Feshchenko} reduced the
sharp norm bound for one sweep of orthogonal projections under a
generalized Friedrichs number constraint to a matrix problem. For $n\ge2$ and
$1/n<\alpha<1$, put
\begin{equation}\label{problem}
\begin{aligned}
 \G_n(\alpha)&=\{G=G\T\in\mathbb R^{n\times n}:
       \diag G=\one,\quad 0\preceq G\preceq n\alpha I\},\\
 F_n(\alpha)&=\max_{G\in\G_n(\alpha)}\prod_{i=1}^{n-1}|G_{i,i+1}|,
 \qquad E_n(\alpha)=-n\log F_n(\alpha).
\end{aligned}
\end{equation}
Here $\preceq$ denotes the positive semidefinite order. Since $\tr(G/n)=1$,
at $\alpha=1/2+d$ with $d<0$ at least $-2d$ of this trace must lie
outside any given plane. We determine the cost of this constraint
as $n$ grows.

For three projections, Feshchenko \cite[Theorem~2.2]{Feshchenko}
found that $F_3$ equals $4c^2$ for $c\le1/4$ and $c$ for $c\ge1/4$,
where $c=(3\alpha-1)/2$. The slopes differ at $\alpha=1/2$.
Eriksson \cite{Eriksson} reports an extremal spectral-radius formula
and one-sweep norm bounds. For lines the spectral radius contains an
extra factor $|G_{n,1}|$ beyond the product in \eqref{problem}.

To state the large-$n$ result, let $\lambda>0$ and let $\theta$ be
strictly increasing with $\theta(1-x)=-\theta(x)$ and $|\theta|<\pi/2$,
satisfying
\begin{equation}\label{profile}
 \theta''=-\lambda\sin(2\theta),\qquad \theta'(0)=\theta'(1)=0,\qquad
 \int_0^1\cos^2\theta\,dx=\half .
\end{equation}
Define
\[
 A=\frac12\int_0^1(\theta')^2\,dx,\qquad
 B=\int_0^1\left(\frac{(\theta')^4}{12}-\frac{(\theta'')^2}{24}\right)dx .
\]
Let $\mu$ be the third largest eigenvalue of
\begin{equation}\label{H}
 Hf=\half f''+Vf,\qquad V=\half(\theta')^2+\lambda\cos^2\theta,
 \qquad f'(0)=f'(1)=0 .
\end{equation}

\begin{theorem}\label{main}
The pair $(\theta,\lambda)$ exists and is unique. The three largest
eigenvalues of \eqref{H} are $\lambda,0,\mu$ in decreasing order,
with $\mu<0$. For fixed $M\ge0$, uniformly for $|\tau|\le M$,
\begin{equation}\label{expansion}
 E_n\left(\frac12+\frac{\tau}{n^2}\right)
 = A+\frac{B-\lambda\tau+2\mu\min\{\tau,0\}}{n^2}+O_M(n^{-4}).
\end{equation}
There are constants $\epsilon,C>0$ such that for all sufficiently large
$n$ there exist $L_n=\lambda+O(n^{-2})$ and $\nu_n=\mu+O(n^{-2})$
for which, whenever $|d|\le\epsilon$,
\begin{equation}\label{local}
 0\le E_n(\half+d)-E_n(\half)+L_nd-2\nu_n\min\{d,0\}\le Cd^2 .
\end{equation}
Every maximizer at $\alpha=1/2+d$ in this interval has rank two for
$d\ge0$ and rank three for $d<0$. The one-sided derivatives satisfy
\[
 E'_{n,+}(\half)-E'_{n,-}(\half)=-2\nu_n\longrightarrow-2\mu>0 .
\]
\end{theorem}

Estimate \eqref{local} determines both slopes before taking the limit.
At $d=\tau/n^2$ the linear term and discretization error have the
same scale.

\section{Projection norms and optimizer ranks}

Let $M_i$ be closed subspaces of a real or complex Hilbert space,
$M=\bigcap_i M_i$, and $S_i=M_i\cap M^\perp$. The generalized Friedrichs
number \cite{BGM} is the supremum of
$\sum_{i\ne j}\operatorname{Re}\langle x_i,x_j\rangle/
((n-1)\sum_i\|x_i\|^2)$ over nonzero tuples with $x_i\in S_i$,
with value zero for an empty supremum. By expanding the square,
the bound $(n\alpha-1)/(n-1)$ on this number is equivalent to
\[
 \left\|\sum_i x_i\right\|^2\le n\alpha\sum_i\|x_i\|^2
 \qquad(x_i\in S_i).
\]
Under this condition the sharp upper bound for
$\|P_{M_n}\cdots P_{M_1}-P_M\|$, with $P_N$ the orthogonal projection
onto $N$, is $F_n(\alpha)$.

Indeed, the difference vanishes on $M$ and acts on $M^\perp$ by
successive projections onto $S_i$. For a unit input there, normalize
the successive outputs to $u_i$, stopping if any output is zero.
Otherwise the final norm equals the first output norm times
$\prod_{i<n}|\langle u_i,u_{i+1}\rangle|$. Adjacent inner products
are real since each is the norm of the projection of $u_i$ onto
$S_{i+1}$. Taking real multiples of $u_i$ in the bound above gives
$G=(\operatorname{Re}\langle u_i,u_j\rangle)_{ij}\in\G_n(\alpha)$.
Conversely, realize any feasible $G$ by real unit vectors. Their
lines have trivial common intersection since coincident lines would
give an eigenvalue $n$. The spectral cap gives the required inequality
on these lines, and starting on the first line realizes the product.

The feasible set is compact and contains $(1-b)I+b\one\one\T$ for
$0<b<(n\alpha-1)/(n-1)$. Thus every optimizer has nonzero adjacent
entries, called edges below. Conjugation by successive choices of
diagonal signs makes all edges positive and preserves the spectrum.
Thus $E_n$ is the minimum of $\E(G)=-n\sum_{i<n}\log G_{i,i+1}$ over
feasible matrices with positive edges.

\begin{proposition}\label{rank}
For $k=\lceil1/\alpha\rceil$, every optimizer has rank $k$.
The positive eigenvalues of $G/n$ are $k-1$ copies of $\alpha$
and one copy of $1-(k-1)\alpha$.
\end{proposition}

\begin{proof}
Fix an optimizer $G$ with positive edges. Put $m=n\alpha$ and let
$W$ be symmetric tridiagonal with zero diagonal and
$W_{i,i+1}=1/(2G_{i,i+1})$. Differentiating the log product along
the segment to any feasible $X$ gives $\tr(W(X-G))\le0$, since
the edges stay positive initially (cf.\ \cite[Proposition~2.1]{Feshchenko}).

The convex set
\[
 \{(\diag X,t):0\preceq X\preceq mI,\quad t\le\tr(WX)\}
\]
is closed by compactness of the matrix interval. At its boundary point
$(\one,\tr(WG))$ take a supporting hyperplane with outward normal
$(v,r)\ne0$. Unboundedness below gives $r\ge0$. If $r=0$, then
$v$ supports $[0,m]^n$ at the interior point $\one$ since $m>1$,
forcing $v=0$. Thus $r>0$ and $G$ maximizes $\tr(DX)$ over the full
matrix interval for $D=W+\diag(v/r)$.

For each eigenvalue the tridiagonal recurrence determines an eigenvector
from its first entry, so $D$ has simple spectrum. In its eigenbasis
the diagonal of $X$ lies in $[0,m]^n$. Taking $m$ times the positive
spectral projection attains the maximum. Equality forces diagonal
entries of $G$ equal to $m$ on positive modes and zero on negative
modes. A zero diagonal entry of $G$ or $mI-G$ forces the corresponding
row to vanish by the two-by-two principal minors. Only the restriction
to $\ker D$ remains free, in dimension at most one. The trace $n$
therefore gives the stated list even when $1/\alpha$ is integral.
\end{proof}

\section{Shooting for the planar factor}

Set $h=1/n$, $x_i=(i-1/2)h$ and $\Delta_i u=u_{i+1}-u_i$. Write
\[
 \av{u}=h\sum_{i=1}^n u_i,\quad \ip{u}{v}=\av{uv},\quad
 \ns{u}=\max_i|u_i|+\max_{i<n}|\Delta_i u|/h .
\]
Functions and products of vectors act componentwise. Constants in
the estimates below are independent of sufficiently large $n$.

\begin{lemma}\label{continuous}
For $y''=-L\sin(2y)$, $y(0)=-a$, $y'(0)=0$, put
\[
 R(a,L)=\left(y'(1),\int_0^1\cos^2y\,dx-\half\right).
\]
There is a unique solution of \eqref{profile} with the stated symmetry,
range and monotonicity. At $(a_*,\lambda)=(-\theta(0),\lambda)$,
$DR$ is invertible.
\end{lemma}

\begin{proof}
For $0<a<\pi/2$ and $L>0$, the initial acceleration is positive and
$(y')^2=2L(\sin^2a-\sin^2y)$. Put $k=\sin a$,
$q(u)=\sqrt{1-k^2\sin^2u}$ and
\[
 K=\int_0^{\pi/2}\frac{du}{q(u)},\qquad J=\int_0^{\pi/2}q(u)\,du .
\]
Until the first turn at $+a$, the substitution $\sin y=k\sin u$
gives $dx=du/(\sqrt{2L}\,q(u))$. Hence the travel time $T$ and mean are
\[
 T=2K/\sqrt{2L},\qquad T^{-1}\int_0^T\cos^2y\,dx=J/K .
\]
Uniqueness gives $y(T-x)=-y(x)$. Since $J'(k)<0<K'(k)$ on $(0,1)$
and $K$ diverges at one while $J$ stays bounded, $J/K$ decreases
from one to zero. Thus $K=2J$ determines $a_*$, as in the elliptic
equation for the figure-eight elastica with parameter $k^2$
\cite[section~2]{Miura}. Strict increase requires $T=1$, giving
$\lambda=2K^2$.

Differentiating $y'(T)=0$ at the solution yields
$dR_1=-y''(1)\,dT$, where $y''(1)\ne0$ and $T_L=-T/(2L)\ne0$.
Along $T=1$, $R_2$ has strictly negative derivative in $a$.
Hence $DR$ is invertible.
\end{proof}

\begin{lemma}\label{grid}
Consider a smooth family $y''=F(x,y;\xi)$ on $[0,1]$ with
$y'(0)=0$. Start with $U_1=y(0)$ and $P_0=0$ and update
\[
 P_i=P_{i-1}+hF(x_i,U_i;\xi)+O(h^3),\qquad
 U_{i+1}=U_i+hP_i+O(h^3),
\]
omitting the last position update at $i=n$. Assume the remainders
are $O(h^3)$ through two derivatives in state and parameters on
bounded sets. Then $U_i-y(x_i)$ and $P_i-y'(ih)$ are $O(h^2)$
uniformly on compact parameter sets, also after one parameter derivative.
\end{lemma}

\begin{proof}
Midpoint integration of acceleration and velocity gives defects
$O(h^3)$ for the exact samples and their first parameter derivatives.
The initial error is $O(h^2)$ since $y'(0)=0$ identically.
Adjoin the first derivatives to the state. Each update then has
Lipschitz constant $1+Ch$ on a box enclosing the exact augmented
trajectory with unit margin. Up to a first exit the error is bounded
by $(1+Ch)^{2n}(Ch^2+2nCh^3)=O(h^2)$, precluding exit for small $h$.
\end{proof}

Our smooth, globally Lipschitz systems have smooth parameter dependence.
We also use a root estimate.
On a closed ball of radius $r$ about $b$, if an invertible $D$ satisfies
\[
 \sup_z\|I-D^{-1}Df(z)\|\le1/2,\qquad \|D^{-1}f(b)\|\le r/2 ,
\]
then $z\mapsto z-D^{-1}f(z)$ contracts the ball into itself.
Its unique fixed point is within $2\|D^{-1}f(b)\|$ of $b$.

For a planar factor the edge $\cos(\Delta_i\phi)$ contributes
$-h^{-1}\log\cos(\Delta_i\phi)$ to the energy. Using its derivative
$p_i=h^{-1}\tan(\Delta_i\phi)$, start at $\phi_1=-a$, $p_0=0$ and set
\begin{equation}\label{shoot}
 p_i=p_{i-1}-hL\sin(2\phi_i),\qquad
 \phi_{i+1}=\phi_i+\arctan(hp_i)
\end{equation}
through $i=n$, again omitting the last position update.

\begin{lemma}\label{angles}
In a fixed small ball about $(a_*,\lambda)$ there is a unique pair
$(a_n,L_n)=(a_*,\lambda)+O(h^2)$ giving
$p_n=0$ and $\av{\cos^2\phi}=1/2$. For $v_i=\theta(x_i)$,
\begin{equation}\label{estimate}
 \ns{\phi-v}+\max_{0\le i\le n}|p_i-\theta'(ih)|=O(h^2),
 \qquad \phi_{n+1-i}=-\phi_i .
\end{equation}
\end{lemma}

\begin{proof}
Since $\arctan(hp)-hp=O(h^3)$ in $C^2$ for bounded $p$,
Lemma~\ref{grid} and midpoint quadrature give
$(p_n,\av{\cos^2\phi}-1/2)=R(a,L)+O(h^2)$ in $C^1$ near the root.
Apply the root estimate with $b=(a_*,\lambda)$ and $D=DR(b)$
from Lemma~\ref{continuous}, choosing the radius by continuity of
$DR$ and then taking $n$ large. This proves the parameter bound.
Smooth dependence gives the value errors, and
$\Delta_i\phi/h=p_i+O(h^2)$ while $\Delta_i v/h=\theta'(ih)+O(h^2)$.
Finally $-\phi_{n+1-i},p_{n-i}$ solve \eqref{shoot} with parameters
$(\phi_n,L_n)$ and the same terminal and mean conditions.
Since $\theta'(1)=0$, $\phi_n=a_*+O(h^2)$. Local uniqueness gives
the symmetry.
\end{proof}

\section{The three leading eigenvalues}

\begin{lemma}\label{neumann}
The first three eigenvalues of \eqref{H} are $\lambda>0$, $0$ and
$\mu<0$. For the solution of
\[
 f''=2(\eta-V)f,\qquad f(0;\eta)=1,\qquad f'(0;\eta)=0,
\]
they are simple zeros of $f'(1;\eta)$, and $f(1;\mu)>0$.
\end{lemma}

\begin{proof}
Differentiation using \eqref{profile} gives
$H\cos\theta=\lambda\cos\theta$ and $H\sin\theta=0$ with Neumann
data. By the Sturm oscillation theorem for the regular separated
problem $-H$, the eigenfunctions in decreasing order for $H$ have
$0,1,2,\ldots$ interior zeros, all simple. The first two functions
above have zero and one such zero, respectively. The third therefore
has negative eigenvalue and, starting at one, ends positive.
For $g=\partial_\eta f$ we have $(fg'-f'g)'=2f^2$. At any eigenvalue
this gives $f(1)g'(1)=2\int_0^1 f^2\,dx>0$, proving simplicity of the
shooting zero.
\end{proof}

For the angles of Lemma~\ref{angles} set
\[
 c=\cos\phi,\qquad s=\sin\phi,\qquad G^0=cc\T+ss\T .
\]
By symmetry and the mean condition,
$\ip{c}{s}=0$ and $\ip{c}{c}=\ip{s}{s}=1/2$, so $G^0\in\G_n(1/2)$.
Write $g_i=G^0_{i,i+1}=\cos(\Delta_i\phi)>0$,
$b_i=1/g_i=\sqrt{1+h^2p_i^2}$ and $b_0=b_n=1$.
Define a symmetric tridiagonal matrix by
\begin{equation}\label{matrix}
 (T_n)_{i,i+1}=\frac{b_i}{2h^2},\qquad
 (T_n)_{ii}=L_nc_i^2-\frac{\deg(i)}{2h^2},
\end{equation}
where $\deg(i)$ counts path neighbors. Its diagonal gives
\begin{equation}\label{two}
 T_nc=L_nc,\qquad T_ns=0 .
\end{equation}
Indeed, in the frame $e_i=(c_i,s_i)$, $e_i^\perp=(-s_i,c_i)$,
the right and left neighbors divided by their edge cosines are
$e_i+hp_i e_i^\perp$ and $e_i-hp_{i-1}e_i^\perp$, respectively.
Thus, including endpoints since $p_0=p_n=0$,
\begin{align*}
 ((T_nc)_i,(T_ns)_i)
 &=L_nc_i^2 e_i+\frac{p_i-p_{i-1}}{2h}e_i^\perp\\
 &=L_nc_i^2 e_i-L_ns_ic_i e_i^\perp=(L_nc_i,0).
\end{align*}

\begin{lemma}\label{third}
For large $n$ the three largest eigenvalues of $T_n$ are $L_n,0,\nu_n$
in decreasing order, with $\nu_n=\mu+O(h^2)$. There is an eigenvector
$w$ for $\nu_n$ satisfying
\[
 \ip{w}{w}=1,\qquad w_{n+1-i}=w_i,\qquad \ns{w}\le C .
\]
\end{lemma}

\begin{proof}
Using \eqref{estimate} and averaging $(\theta')^2$ symmetrically
about $x_i$, we obtain, also for the endpoint cells,
\[
 V_i^n:=L_nc_i^2+\frac{b_i+b_{i-1}-2}{2h^2}
 =L_nc_i^2+\frac{p_i^2+p_{i-1}^2}{4}+O(h^2)=V(x_i)+O(h^2).
\]
Expanding squares gives
\begin{equation}\label{form}
 \ip{u}{T_nu}=-\frac1{2h}\sum_{i<n}b_i(\Delta_i u)^2+\av{V^n u^2}.
\end{equation}
Hence any fixed $C_0>\max\{\lambda,1+\max V\}$ bounds the spectrum
from above for large $n$. Choose $\beta$ strictly between the fourth
and third eigenvalues of $H$.

Start with $U_1=1$, $P_0=0$ and update
\[
 P_i=P_{i-1}+2h(\eta-V_i^n)U_i\quad(i\le n),\qquad
 U_{i+1}=U_i+hP_i/b_i\quad(i<n).
\]
Substituting $P_i=b_i\Delta_iU/h$ on interior edges shows that
$P_n=0$ is equivalent to $T_nU=\eta U$. No eigenvector starts with
zero by tridiagonal recursion. Since $b_i=1+O(h^2)$ and
$V_i^n-V(x_i)=O(h^2)$, both corrections to the updates of
Lemma~\ref{grid} are $O(h^3)$ through two derivatives in state and
$\eta$ on bounded sets. Thus
\[
 P_n(\eta)=f'(1;\eta)+O(h^2)\quad\text{in }C^1[\beta,C_0].
\]
By Lemma~\ref{neumann} the limit has exactly three roots there.
On disjoint small closed intervals around them the derivative stays
away from zero and endpoint signs differ. Each contains one discrete
root at distance $O(h^2)$ by the mean value theorem. Away from the
intervals the limit is bounded away from zero. This proves the
ordering by \eqref{two} and the upper spectral bound.

At $\nu_n$, $U_i=f(x_i;\mu)+O(h^2)$ and the $P_i$ are bounded.
Thus $\ns{U}\le C$ and $\ip{U}{U}\to\int_0^1 f(x;\mu)^2\,dx>0$.
Reflection commutes with $T_n$ by \eqref{estimate} and acts by a
sign on the simple eigenspace. Since $U_n\to f(1;\mu)>0$ and $U_1=1$,
the sign is positive. Normalize $U$ to obtain $w$.
\end{proof}

\section{Matching bounds on both sides of the threshold}

Put $\alpha=1/2+d$, $\rho=\max\{0,-2d\}$ and $Q(G)=h\tr(T_nG)$.
For unit diagonal and positive edges, \eqref{matrix} gives
$Q(G-G^0)=h^{-1}\sum_{i<n}(G_{i,i+1}-g_i)/g_i$.
By convexity of $-\log$,
\begin{equation}\label{tangent}
 \E(G)=\E(G^0)-Q(G-G^0)+R_G,\qquad R_G\ge0 .
\end{equation}
If both sets of edges are at least $1/2$, Taylor's theorem gives
$R_G\le2h^{-1}\sum_{i<n}(G_{i,i+1}-g_i)^2$.

In a decreasing orthonormal eigenbasis of $T_n$, the diagonal entries
$q_j$ of $hG$ for $G\in\G_n(\alpha)$ lie in $[0,\alpha]$ and sum to one.
Thus $\sum_{j\ge3}q_j\ge\rho$. Since $\nu_n<0$, Lemma~\ref{third}
gives
\[
 Q(G)\le L_nq_1+\nu_n\sum_{j\ge3}q_j\le L_n\alpha+\nu_n\rho,
 \qquad Q(G^0)=L_n/2 .
\]
At $d=0$ this proves global optimality of $G^0$ by \eqref{tangent}
and the sign reduction. In general,
\begin{equation}\label{lower}
 E_n(\half+d)\ge E_n(\half)-L_nd-\nu_n\rho .
\end{equation}

Adding a column $\sqrt\rho\,w$ to $(c,s)$ would change the diagonal.
We restore unit row lengths by a radial factor and use two scalar
parameters to correct the resulting column inner products.

\begin{lemma}\label{trial}
For some fixed $\epsilon\in(0,1/6)$ and $|d|\le\epsilon$ there are
pairwise orthogonal vectors $X,Y,z$ such that
\begin{gather}
 X^2+Y^2+\rho z^2=\one,\qquad
 (\ip{X}{X},\ip{Y}{Y},\ip{z}{z})=(\alpha,1-\alpha-\rho,1),
 \label{exact}\\
 \ns{X-c}+\ns{Y-s}+\ns{z-w}\le C|d| .\label{close}
\end{gather}
In particular $G=XX\T+YY\T+\rho zz\T$ belongs to $\G_n(\alpha)$.
\end{lemma}

\begin{proof}
For small $t,u$ set
\begin{gather*}
 \psi=\phi+t\sin(2\phi),\qquad z=\frac{w+uc}{\sqrt{1+u^2/2}},\\
 r=\sqrt{\one-\rho z^2},\qquad X=r\cos\psi,\quad Y=r\sin\psi .
\end{gather*}
Since $w\perp c$, $\ip{z}{z}=1$. Lemma~\ref{third} bounds the
radicand for $r$ below by $1/2$ in a fixed neighborhood of the origin.
Under reflection $X,z$ are even and $Y$ is odd. It remains to solve
\[
 \mathcal F(t,u,d,\rho)=(\ip{X}{X}-1/2-d,\ \ip{z}{X})=0 .
\]
Temporarily treat $d,\rho$ as independent. At the origin
$\mathcal F=0$, $z_u=c$ and
\[
 D_{(t,u)}\mathcal F(0)=
 \begin{pmatrix}
 -\av{\sin^2(2\phi)}&0\\
 -\ip{w}{s\sin(2\phi)}&1/2
 \end{pmatrix}.
\]
The first diagonal entry tends to $-\int_0^1\sin^2(2\theta)\,dx<0$,
so the inverses are uniformly bounded. All first and second partial
derivatives of $\mathcal F$ are uniformly bounded by the radicand
bound, $\ns{w}\le C$ and $hn=1$. Thus the displayed derivative
changes by at most $C(|t|+|u|+|d|+|\rho|)$, and
$\|\mathcal F(0,0,d,\rho)\|\le C(|d|+|\rho|)$. Apply the root
estimate of section~3 with the displayed matrix, first fixing the
radius in $(t,u)$ and then taking $|d|$ small with $\rho\le2|d|$.
This gives $|t|+|u|\le C|d|$.

The row identity holds by construction and its average determines
$\ip{Y}{Y}$. The squared $h$-norms of $X,Y,\sqrt\rho\,z$ give the
eigenvalues of $hG$ up to zeros. They are
\[
 \begin{cases}
  \alpha,\ 1-\alpha,\ 0 & d\ge0,\\
  \alpha,\ \alpha,\ -2d & d<0,
 \end{cases}
\]
all in $[0,\alpha]$ since $\epsilon<1/6$.

The difference product rule gives $\ns{ab}\le\ns{a}\ns{b}$.
Hence $\ns{z-w}\le C|u|$ and $\ns{r-\one}\le C\rho$ by the
Lipschitz bound for the square root on $[1/2,1]$.
By \eqref{estimate} the $t$-derivatives of $\cos\psi,\sin\psi$,
namely $-\sin\psi\sin(2\phi),\cos\psi\sin(2\phi)$, have bounded
$\ns{\cdot}$. Integration in $t$ proves \eqref{close}.
\end{proof}

\begin{proposition}\label{match}
For the matrix of Lemma~\ref{trial},
$\E(G)\le E_n(\half)-L_nd-\nu_n\rho+Cd^2$ uniformly in $n$.
\end{proposition}

\begin{proof}
Consecutive unit rows satisfy
\[
 2(1-G_{i,i+1})=(\Delta_i X)^2+(\Delta_i Y)^2+\rho(\Delta_i z)^2 .
\]
All differences are $O(h)$. The first two differ from $\Delta_i c$
and $\Delta_i s$ by $O(h|d|)$ by \eqref{close}. Hence
$G_{i,i+1}-g_i=O(h^2|d|)$ and both edges exceed $1/2$ for large $n$.
Consequently $R_G=O(h^2d^2)$ in \eqref{tangent}.

Although $\|T_n\|$ grows with $n$, its quadratic form on the column
corrections stays bounded. For $T_ne=\kappa e$ with $|\kappa|\le C$,
symmetry and \eqref{form} give
\[
 |\ip{v}{(T_n-\kappa I)v}|
 =|\ip{v-e}{(T_n-\kappa I)(v-e)}|\le C\ns{v-e}^2 ,
\]
since $b_i,V_i^n$ are bounded and
$h^{-1}\sum_{i<n}(\Delta_i a)^2\le\ns{a}^2$.
Apply this to $(v,e)=(X,c),(Y,s),(z,w)$. By \eqref{exact}--\eqref{close},
\[
 Q(G)=\ip{X}{T_nX}+\ip{Y}{T_nY}+\rho\ip{z}{T_nz}
     =L_n\alpha+\rho\nu_n+O(d^2).
\]
Substitution in \eqref{tangent} proves the assertion.
\end{proof}

Since $-\nu_n\rho=2\nu_n\min\{d,0\}$, Proposition~\ref{match} and
\eqref{lower} prove \eqref{local}. Dividing by $d$ on the two sides gives
\[
 E'_{n,-}(\half)=-L_n+2\nu_n,\qquad E'_{n,+}(\half)=-L_n .
\]
The jump follows from Lemma~\ref{third}, and Proposition~\ref{rank}
gives the ranks since $\alpha>1/3$.

\section{The energy at the threshold}

\begin{lemma}\label{energy}
We have $E_n(1/2)=A+h^2B+O(h^4)$.
\end{lemma}

\begin{proof}
For $|\Delta_i u|<\pi/2$ put
$\J(u)=-h^{-1}\sum_{i<n}\log\cos(\Delta_i u)$.
By optimality $E_n(1/2)=\J(\phi)$. Let $v_i=\theta(x_i)$ and
$e=v-\phi$. By \eqref{estimate}, $\ns{e}=O(h^2)$. Taylor expansion
using $\tan(\Delta_i\phi)=hp_i$ gives
\begin{align}
 \J(v)-\J(\phi)
 &=\sum_{i<n}p_i\Delta_i e+
 O\left(h^{-1}\sum_{i<n}(\Delta_i e)^2\right)\notag\\
 &=L_n\av{\sin(2\phi)e}+O(h^4)\notag\\
 &=-L_n\left(\av{\cos^2 v}-\half\right)+O(h^4).\label{variation}
\end{align}
Here $\Delta_i e=O(h^3)$, and summation by parts gives
$-\sum_{i=1}^n(p_i-p_{i-1})e_i$ by $p_0=p_n=0$. We used
\eqref{shoot} and then expanded $\cos^2(\phi+e)$ about $\phi$,
using $\av{\cos^2\phi}=1/2$.

For $f\in C^4[0,1]$ the composite midpoint and trapezoidal rules
on this mesh both have the form
\[
 \int_0^1 f\,dx+a h^2(f'(1)-f'(0))+O(h^4),
 \qquad a=-1/24,\ 1/12,
\]
respectively. Indeed, on cell $i$ the integral and trapezoid equal
$hf(x_i)+b h^3 f''(x_i)+O(h^5)$ with $b=1/24,1/8$, respectively.
Sum and use second-order midpoint quadrature for $f''$.
Since $(\cos^2\theta)'$ vanishes at both ends, the midpoint error
in \eqref{variation} is $O(h^4)$. Thus $\J(\phi)=\J(v)+O(h^4)$.

At each edge,
$\Delta_i v=h\theta'(ih)+h^3\theta'''(ih)/24+O(h^5)$.
Using $-\log\cos t=t^2/2+t^4/12+O(t^6)$ yields
\[
 \J(v)=h\sum_{i=1}^{n-1}
 \left[\frac{(\theta')^2}{2}
 +h^2\left(\frac{(\theta')^4}{12}+\frac{\theta'\theta'''}{24}\right)
 \right](ih)+O(h^4).
\]
Both coefficients vanish at the endpoints, so the sums are trapezoidal.
The derivative of the leading coefficient vanishes there as well.
Replacing both sums by integrals therefore costs $O(h^4)$ in total.
Finally $\int_0^1\theta'\theta'''\,dx=-\int_0^1(\theta'')^2\,dx$
by the Neumann conditions, giving $B$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Lemmas~\ref{continuous} and~\ref{neumann} give the continuous assertions.
Combining \eqref{local} with Lemmas~\ref{angles}, \ref{third}
and~\ref{energy} gives
\[
 E_n(\half+d)=A+h^2B-\lambda d+2\mu\min\{d,0\}
              +O(h^4+h^2|d|+d^2).
\]
For $d=\tau h^2$, $|\tau|\le M$, eventually $|d|\le\epsilon$ and
the error is $O_M(h^4)$, proving \eqref{expansion}.
\end{proof}

\section{Numerical values and further questions}

We obtain $A\approx3.51373780$, $B\approx4.11545112$ and
$-2\mu\approx22.899948$ numerically. Bisect $K-2J=0$ in
$k^2\in[0,0.99]$. In the variable $u$ of Lemma~\ref{continuous},
\[
 dx/du=(2Kq)^{-1},\quad \theta'=2Kk\cos u,\quad
 \theta''=-2\lambda k\sin u\,q,\quad \cos\theta=q .
\]
Use midpoint quadrature on $[-\pi/2,\pi/2]$ for the integrals
and classical fourth-order Runge--Kutta for $(f,f')$ with both
right-hand sides multiplied by $dx/du$. Bisect $f'(1;\eta)=0$
on $[-20,-5]$, checking two sign changes of $f$. The values above
use $2048$ subintervals and $55$ steps per bisection.

For fixed $k\ge3$, does the cost per unit trace of the new dimension
just below $\alpha=1/k$ also have a positive limit?

\bibliographystyle{plain}
\bibliography{refs}
\end{document}